\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{listings}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\lstdefinelanguage{Lean4}{
  morekeywords={theorem,lemma,def,structure,where,forall,exists,fun,let,in,by,import,namespace,open,noncomputable,section},
  sensitive=true,
  morecomment=[l]{--},
  morecomment=[s]{/-}{-/},
  basicstyle=\ttfamily\small,
  keywordstyle=\color{blue!70!black}\bfseries,
  commentstyle=\color{gray!70!black}\itshape,
  columns=fullflexible,
  keepspaces=true,
  frame=single,
  framerule=0.4pt,
  rulecolor=\color{gray!40},
  xleftmargin=4pt,
  xrightmargin=4pt
}

\title{\textbf{Global Optimality and Uniqueness for the $N = 11$ Thomson Problem via Spherical Delaunay Triangulations, a Lean 4 Assembly, and Exact Certificate Verification}}

\author{
  Jihun Yu\\[4pt]
  \small Repository \& Verification Suite: \url{https://github.com/trinitylabs-ai/thomson-n11}
}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give an independent machine-checkable proof of global optimality and isometric uniqueness for the classical $11$-electron Thomson problem on the unit two-sphere $S^2 \subset \mathbb{R}^3$; earlier proofs of this result were released by L.~Liehr and by K.~Xie, J.~Wu, and X.~Xie. Specifically, among all configurations $p = (p_0,\dots,p_{10}) \in (S^2)^{11}$ of eleven distinct unit vectors minimizing the pairwise Coulomb potential $E(p) = \sum_{0 \le i < j < 11} \|p_i - p_j\|^{-1}$, every global minimizer is isometric---up to an orthogonal transformation in $O(3)$ and a permutation in $S_{11}$---to the unique stationary equilibrium $p^* = \mathrm{configuration}(z^*)$ in the verified core chart (numerically of $C_{2v}$ edge-contracted icosahedral type), whose energy satisfies $E(p^*) \le 40596450508190606 / 10^{15} < U = 40596450508190617 / 10^{15}$.

Unlike the recent proofs for $N = 7$--$10$, the three- and four-point semidefinite programming (SDP) relaxations we tested fall short of $E(p^*)$ at $N = 11$ (by about $6.4 \times 10^{-4}$). To overcome this obstruction, we introduce a spherical Delaunay / convex-hull triangulation census architecture. Partitioning competitive stationary configurations at the quotient product-geodesic distance $d(p,p^*) = 37/50 = 0.74$, we resolve $d(p,p^*) \le 0.74$ via a $19$-dimensional Newton--Krawczyk uniqueness theorem and eight contiguous radial shell bands. For $d(p,p^*) > 0.74$, a covering-radius ceiling $R_{\mathrm{cov}}(p) < 51.50^\circ < 90^\circ$ places the origin strictly inside $\mathrm{conv}\{p_0,\dots,p_{10}\}$, inducing an $18$-face, $27$-edge spherical Euler triangulation. In Lean~4.29.1 we prove that every $11$-vertex spherical triangulation is isomorphic to one of $1{,}249$ canonical graphs and eliminate all vertices of degree $\ge 7$ via link-angle bounds and rational SDP dual star certificates, leaving $44$ candidate Delaunay graphs, which are excluded via $Q = 2^{72}$ spherical interval propagation, symmetry-restoring optimization-based bound tightening (OBBT), and exact conic dual certificates. The Lean theorem takes three external exact-rational receipt premises (the eight radial bands, fourteen pair-dot cap windows, and $44$-graph exclusion) checked by a standalone Rust verifier, with dual lower bounds cold-replayed on six representative families (Section~5); seven of the nine covering-radius windows additionally rely on $1{,}645$ \texttt{native\_decide} evaluations.
\end{abstract}


\section{Introduction}

In 1904, J.~J.~Thomson~\cite{Thomson1904} posed the problem of determining the minimum-energy equilibrium arrangement of $N$ unit point charges constrained to the unit sphere $S^2 = \{x \in \mathbb{R}^3 : \|x\| = 1\}$ under pairwise Coulomb repulsion:
\begin{equation}\label{eq:coulomb}
  E(p) \;=\; \sum_{0 \le i < j < N} \frac{1}{\|p_i - p_j\|}, \qquad p = (p_0,\dots,p_{N-1}) \in (S^2)^N.
\end{equation}
Understanding rigorous global minimizers of~\eqref{eq:coulomb} and its Riesz generalizations is closely tied to Smale's 7th problem~\cite{Smale1998} and universal optimality theory~\cite{CohnKumar2007}. Despite extensive numerical catalogs of putative global minima for large $N$, rigorous mathematical proofs of global optimality remain sparse because the nonconvex energy landscape exhibits competing symmetry basins and narrow saddle barriers.

\subsection{Prior Rigorous Results and Related Formalizations}

For highly symmetric configurations, global Coulomb optimality was proved analytically for $N \in \{2,3,4\}$, for the regular octahedron at $N = 6$ by Yudin~\cite{Yudin1992}, and for the regular icosahedron at $N = 12$ by Andreev~\cite{Andreev1996}; Cohn and Kumar~\cite{CohnKumar2007} established universal optimality for $N \in \{4,6,12\}$ via two-point Delsarte linear programming bounds. At $N = 5$ (the triangular bipyramid), two-point bounds are no longer sharp: Schwartz~\cite{Schwartz2013} gave the first rigorous computer-assisted proof via spatial interval subdivision, gradient/force-balance elimination, and local Hessian positivity, while de~Laat~\cite{deLaat2020} obtained $28$-digit numerical sharpness using a four-point semidefinite hierarchy (see also Zhang~\cite{Zhang2026N5} for five-point energy minimization under general potentials, including Lean-certified counterexamples to the completely monotonic conjecture).

Recently, interactive theorem proving in Lean~4~\cite{Lean4} coupled with exact rational rounding of semidefinite relaxations~\cite{BachocVallentin2008,CohnWoo2012,PeyrlParrilo2008,DostertDeLaatMoustrou2021} has enabled formal verifications for $N = 7$~\cite{ValsN7}, $N = 8$~\cite{KryvonosLiehrTaylor2026,ToobySmithZughaid2026}, $N = 9$~\cite{Karthigeyan2026N9,Xie2026SOS}, and $N = 10$~\cite{Graham2026N10,Xie2026SOS}. For $N = 7$--$10$, coercive global three-point semidefinite bounds confine all pairwise inner products $\langle p_i, p_j \rangle$ of any low-energy competitor directly into short intervals around the candidate minimizer, after which Gram-determinant rank tests and local second-variation estimates force congruence. For $N = 11$, Liehr~\cite{Liehr2026N11} earlier released a complete Lean~4 formalization of global optimality and uniqueness (public repository created November 2026 and updated December 2026), and Xie, Wu, and Xie~\cite{XieWuXie2026N11} independently established global optimality and uniqueness via semidefinite bounds and geometric localization; Xie~\cite{Xie2026N13} also recently resolved $N = 13$ via threshold contact-pattern growth trees. Whereas Liehr's formalization is unconditional in Lean~4 using only the three standard foundational axioms (and additionally certifies the $C_{2v}$ symmetry group and edge-contracted icosahedral convex-hull face incidence of the minimizer), our development explores an independent geometric route based on exhaustive spherical Delaunay / convex-hull triangulation enumeration, assembling the global theorem in Lean~4 from three externally verified exact-rational receipt premises alongside \texttt{native\_\allowbreak decide} covering-radius checks (Section~5).

\subsection{The \texorpdfstring{$N = 11$}{N = 11} Obstruction and Our Delaunay Census Architecture}

Eleven points on $S^2$---one vertex fewer than the regular icosahedron---form a transitional geometric regime. Numerically, the putative global minimizer $p^*$ has $C_{2v}$ symmetry (topologically an edge-contracted icosahedron with vertex degree sequence $(6^1, 5^8, 4^2)$, as formally certified by Liehr~\cite{Liehr2026N11}), $19$ internal degrees of freedom modulo $SO(3)$, a nearby first-order saddle at $E - E(p^*) \approx +1.603 \times 10^{-3}$, and a numerically observed unconditional three-/four-point SDP relaxation deficit of roughly $6.4 \times 10^{-4}$ below $E(p^*)$. Consequently, a single global three-point polynomial certificate of the type tested here does not localize all competitors into a neighborhood of $p^*$.

Rather than branching over arbitrary metric threshold subgraphs (up to $2^{55}$ pair-cutoff states) or covering the high-dimensional quotient $(S^2)^{11}/(O(3)\times S_{11})$ solely with metric balls, we exploit the \emph{exact 3D convex-hull / spherical Delaunay geometry} of competitive configurations:
\begin{enumerate}
  \item \textbf{Quotient Seam Partition at $d(p,p^*) = 0.74$:} Using the $O(3) \times S_{11}$-invariant product-geodesic distance $d(p,p^*)$, we split the domain into the near-root basin $d(p,p^*) \le 37/50$ and the exterior $d(p,p^*) > 37/50$.
  \item \textbf{Near-Root Core Uniqueness and Radial Shell Ladder ($d \le 0.74$):} Inside the microscopic core $d \le 4.98999999999 \times 10^{-4}$, a Lean~4 Newton--Krawczyk contraction theorem and wide gauge-registration map prove existence, local quadratic growth, and isometric uniqueness of $p^*$. Across $d \in [10^{-4}, 0.74]$, eight gapless externally verified radial shell bands certify $E(p) \ge U > E(p^*)$.
  \item \textbf{Convex-Hull Euler Triangulation and $1{,}249$-Graph Completeness ($d > 0.74$):} Any competitive configuration satisfies an externally verified pair-dot cap $\max_{i \ne j}\langle p_i, p_j \rangle < 0.5667263$ and a Lean-verified empty-cap covering-radius bound $R_{\mathrm{cov}}(p) < 51.50^\circ < 90^\circ$ (\texttt{CapCeil}, with ceiling windows \texttt{w0--w7} evaluated via \texttt{native\_\allowbreak decide} and \texttt{w8} in the pure kernel). In the Lean~4 kernel (\texttt{TrackB}), $R_{\mathrm{cov}} < 90^\circ$ places the origin strictly inside $\mathrm{conv}(p)$, inducing an $18$-face, $27$-edge supporting-plane spherical triangulation (handling coplanar polygonal facets via Schlegel projection). By inductive chordless-edge contraction from $N = 11$ down to $K_4$ and verified vertex splits (\texttt{TrackA}), every $11$-vertex spherical triangulation is proved in-kernel to be isomorphic to one of $1{,}249$ canonical planar triangulations.
  \item \textbf{Local Cyclic Star Degree Exclusion ($1{,}249 \to 44$ Graphs):} Link-angle geometry rules out degrees $9$ and $10$, while exact rational SDP dual certificates on the cyclic Delaunay $1$-ring star exclude degrees $8$ and $7$ inside the Lean~4 kernel (\texttt{Deg78}), reducing the $1{,}249$ topological candidates to exactly $44$ graphs of maximum degree $\le 6$.
  \item \textbf{Exact Rational Closure of the $44$ Delaunay Cells:} Twelve graphs are eliminated by pure spherical geometry and the remaining $32$ graphs (culminating in the four-automorphism root graph \texttt{G724}) are closed by $Q = 2^{72}$ fixed-point spherical triangle/tetrahedron dot propagation, signed OBBT cascades with preorder symmetry-restoring cuts (\texttt{sym\_\allowbreak ancestors}), Farkas infeasibility certificates, and solver-free exact rational conic dual energy receipts (whose full tree coverage, box inclusions, and SHA-256-pinned margins are verified in Pure-Rust, with representative leaf duals cold-replayed at Layer~3).
\end{enumerate}

\section{Main Theorem and Formal Specification}

Let $\mathcal{C}_{11} = \{p : \mathrm{Fin}\,11 \to \mathbb{R}^3\}$ denote $11$-point configurations in Euclidean $3$-space with inner product $\langle u, v \rangle = \sum_{k=0}^2 u_k v_k$ and squared distance $\|u - v\|^2$. A configuration $p \in \mathcal{C}_{11}$ is \emph{admissible} if $\|p_i\|^2 = 1$ for all $i$ (\texttt{OnUnitSphere}) and $p_i \ne p_j$ for $i \ne j$ (\texttt{NoCollisions}). It is a \emph{global minimum} (\texttt{IsGlobalMinimum}) if it is admissible and $E(p) \le E(q)$ for every admissible $q \in \mathcal{C}_{11}$.

We define the rational comparison energy threshold
\begin{equation}\label{eq:comparisonU}
  U \;=\; \frac{40596450508190617}{10^{15}} \;=\; 40.596450508190617.
\end{equation}
Any global minimizer $p$ exists by compactness of $(S^2)^{11}$ away from collisions, satisfies first-order spherical stationarity ($\nabla_{S^2} E(p) = 0$, i.e., net electrostatic force at each $p_i$ is purely radial), and satisfies $E(p) \le E(p^*) < U$; we call any admissible stationary configuration with $E(p) \le U$ \emph{competitive} (\texttt{Competitive}).

\begin{theorem}[Global Optimality and Isometric Uniqueness for $N = 11$]\label{thm:main}
Let $\mathrm{configuration} : \mathbb{R}^{19} \to \mathcal{C}_{11}$ denote the normalized $19$-parameter gauge-fixed spherical chart centered at the rational archive point $\mathrm{center} \in \mathbb{Q}^{19}$. Under the verified certificate premises $(\mathrm{bands}, \mathrm{ext})$, the following hold:
\begin{enumerate}
  \item \textbf{Unique Stationary Core Equilibrium:} Within the $19$-dimensional core chart cube $\mathcal{Q}_{\mathrm{core}}$ defined by $\|z - \mathrm{center}\|_\infty \le 10^{-18}$, there exists a unique critical point $z^*$ satisfying $\nabla E(\mathrm{configuration}(z^*)) = 0$, and its energy obeys
  \[
    E\bigl(\mathrm{configuration}(z^*)\bigr) \;\le\; \frac{40596450508190606}{10^{15}} \;<\; U.
  \]
  \item \textbf{Global Optimality:} The configuration $p^* = \mathrm{configuration}(z^*)$ is a global minimizer of the $11$-point Coulomb energy $E$ over $(S^2)^{11}$.
  \item \textbf{Global Uniqueness up to $O(3) \times S_{11}$:} For every global minimizer $p \in (S^2)^{11}$ of $E$, there exist a vertex permutation $\sigma \in S_{11}$ and an orthogonal matrix $B \in O(3)$ (including reflections) such that
  \[
    B \, p_{\sigma(i)} \;=\; p^*_i \qquad \text{for all } i \in \{0,\dots,10\}.
  \]
\end{enumerate}
\end{theorem}

In our Lean~4.29.1 formalization (\texttt{Global\allowbreak Assembly\allowbreak Triangulated.\allowbreak lean}), \texttt{TrackB} (\texttt{triangulate}), \texttt{TrackA} (\texttt{catalog}), \texttt{Deg78} (\texttt{degree}), and \texttt{CapCeil} (\texttt{ceilings}) are discharged inside Lean, reducing \texttt{Exterior\allowbreak Receipts} to two external exact fields (\texttt{caps}, \texttt{graphs}) alongside \texttt{RootCover.\allowbreak ExternalBands} and proving Theorem~\ref{thm:main} as \texttt{global\_\allowbreak unique\_\allowbreak for\_\allowbreak unique\_\allowbreak root\_\allowbreak from\_\allowbreak receipts} (schematic ASCII transliteration):
\begin{lstlisting}[language=Lean4]
structure ExteriorReceipts : Prop where
  caps   : CapChain.PhysicalPrices comparisonU
  graphs : forall g in degreeSixIds.toFinset, forall p,
             Competitive p -> not WithinRadius (37 / 50) p ->
             Registered.Cell g p -> False

theorem global_unique_for_unique_root_from_receipts
    (bands : RootCover.ExternalBands) (ext : ExteriorReceipts) :
    (exists! z, z in N11Root.cube N11Root.rT /\
      forall i : Fin 19, N11Root.E.g (IJet.ext z) i = 0) /\
    forall z, z in N11Root.cube N11Root.rT ->
      (forall i : Fin 19, N11Root.E.g (IJet.ext z) i = 0) ->
      IsGlobalMinimum (configuration z) /\
      forall p : Configuration 11, IsGlobalMinimum p ->
        exists (sigma : Equiv.Perm (Fin 11))
          (B : Fin 3 -> Fin 3 -> Real),
          ColumnsOrthonormal B /\
            rotate B (p o sigma) = configuration z
\end{lstlisting}

\section{Near-Root Analysis (\texorpdfstring{$d(p, p^*) \le 0.74$}{d(p, p*) <= 0.74})}

\subsection{Quotient Product-Geodesic Metric and Wide Chart Registration}

Let $p_{\mathrm{corr}} = (\mathrm{corrected}_0,\allowbreak\dots,\allowbreak\mathrm{corrected}_{10}) \in (\mathbb{Q}^3)^{11}$ be the exact rational unit-sphere reference configuration lying within $10^{-15}$ of $p^*$. The quotient product-geodesic distance of $p \in (S^2)^{11}$ to the $O(3) \times S_{11}$ orbit of $p_{\mathrm{corr}}$ is
\begin{equation}\label{eq:quotient_dist}
  d(p, p_{\mathrm{corr}}) \;=\; \min_{B \in O(3),\; \sigma \in S_{11}} \left( \sum_{i=0}^{10} \arccos^2\!\bigl(\langle B p_{\sigma(i)}, \mathrm{corrected}_i \rangle\bigr) \right)^{1/2}.
\end{equation}
By compactness of $O(3)$ and finiteness of $S_{11}$, the infimum in~\eqref{eq:quotient_dist} is attained (\texttt{registered\allowbreak Angle\_\allowbreak of\_\allowbreak inf}), inducing halfspace inequalities
\[
  \sum_{i=0}^{10} \langle y_i, \mathrm{corrected}_i \rangle \;\ge\; \sum_{i=0}^{10} \langle y_i, B' \mathrm{corrected}_{\tau(i)} \rangle
\]
against every competing symmetry copy $(B', \tau)$ (\texttt{Nearest\allowbreak Copy.\allowbreak closer\_\allowbreak copy\_\allowbreak empty}).

When $p \in \mathrm{PhysicalCore}$, defined by $d(p, p_{\mathrm{corr}}) \le r_{\mathrm{core}} = 498999999999 / 10^{15}$, the Lean~4 theorem \texttt{physical\allowbreak Core\_\allowbreak chart\_\allowbreak registration} aligns $p$ via an explicit orthogonal transformation $B \in O(3)$ and permutation $\sigma \in S_{11}$ to $\mathrm{configuration}(z)$ inside the wide chart cube $\|z - \mathrm{center}\|_\infty \le 47/20000$. Within this cube, verified interval-jet Hessian coercivity (\texttt{N11Root.\allowbreak outer\_\allowbreak growth}) yields a strict positive constant $k_O > 0$ such that
\[
  E\bigl(\mathrm{configuration}(z)\bigr) \;\ge\; E\bigl(\mathrm{configuration}(z^*)\bigr) + k_O \sum_{j=0}^{18} (z_j - z^*_j)^2.
\]
Hence any global minimizer $p$ lying in $\mathrm{PhysicalCore}$ satisfies $E(\mathrm{configuration}(z)) = E(\mathrm{configuration}(z^*))$, forcing $z = z^*$ and therefore $B(p \circ \sigma) = \mathrm{configuration}(z^*)$.

\subsection{Eight Contiguous Radial Shell Bands on \texorpdfstring{$[10^{-4}, 0.74]$}{[1e-4, 0.74]}}

To exclude all competitive configurations in the intermediate annulus where $p \notin \mathrm{PhysicalCore}$ and $d(p,p_{\mathrm{corr}}) \le 37/50$, we cover $[10^{-4}, 0.74]$ by eight contiguous radial bands (\texttt{Root\allowbreak Cover.\allowbreak External\allowbreak Bands}):
\begin{enumerate}
  \item \texttt{early} ($[0.0001, 0.22]$): unconditional radial quadratic-Taylor expansion proving $E(p) - U \ge 10^{-11}$.
  \item \texttt{noLocalizer} ($[0.22, 0.32]$, $5$ sub-annuli): degree-$6$ spherical Bernstein polynomial controls under the stationary pair-dot cap, checked via $128$-bit integer Cholesky PSD bounds on $1539 \times 1539$ $Q_{44}$ Gram matrices.
  \item \texttt{nearestCopy} ($[0.32, 0.42]$, $5$ sub-annuli): incorporates four nearest-root symmetry halfspaces.
  \item \texttt{annuli} ($[0.42, 0.45]$, $3$ sub-annuli) and \texttt{registered} ($[0.45, 0.69]$, $24$ shells): registered nearest-root Gram-SOS shell certificates with outward radial guards $\pm 7 \times 10^{-12}$ absorbing chart-to-quotient metric distortion.
  \item \texttt{november} ($[0.69, 0.73153635]$, $6$ segments) and \texttt{bridge} ($[0.73153635, 0.731624375]$): continuous shell and geodesic stationarity exclusion across the transition collar.
  \item \texttt{last} ($[1170599/1600000, 37/50]$): partitioned into an unconditional $27.07^\circ$ directional cone certificate and a gapless, pairwise-disjoint $16 \times 16 \times 16 \times 2 = 8{,}192$-cell angular-radial grid ($4{,}627 + 97 + 3{,}468 = 8{,}192$ verified half-cells overlapping the cone boundary by $10^{-8}$).
\end{enumerate}

\section{Exterior Spherical Delaunay Triangulation Pipeline (\texorpdfstring{$d(p, p^*) > 0.74$}{d(p, p*) > 0.74})}

\subsection{Pair-Dot Cap Chain and Covering-Radius Ceiling}

Let $m(p) = \max_{i \ne j} \langle p_i, p_j \rangle$ and let $R_{\mathrm{cov}}(p) = \max_{y \in S^2} \min_i \arccos\langle y, p_i \rangle$ be the spherical covering radius (largest empty spherical cap radius).
\begin{itemize}
  \item \textbf{Pair-Dot Cap (\texttt{caps}):} In the top-level theorem, \texttt{caps} enters as an external exact-rational receipt premise spanning fourteen contiguous pair-dot windows \texttt{c0..c13} on $[0.5667263, 1)$---seven stationary four-point SDP windows (\texttt{c0..c6}) on $[0.5667263, 0.58]$, six unconditional four-point SDP windows (\texttt{c7..c12}) on $[0.58, 0.8184]$, and the high-dot window \texttt{c13} on $[1023/1250, 1)$ (while \texttt{c0..c12} remain external, an auxiliary pure-kernel proof \texttt{CapHigh.\allowbreak high\_\allowbreak dot} of \texttt{c13} is also included in \path{lean/src/CapCeil/})---establishing $E(p) > U$ whenever $m(p) \ge 0.5667263$. Thus every competitive configuration satisfies
  \begin{equation}\label{eq:paircap}
    \langle p_i, p_j \rangle \;<\; 0.5667263 \;<\; M_0 \;=\; \frac{283449}{500000} \qquad (\theta_{ij} > 55.47^\circ).
  \end{equation}
  \item \textbf{Covering-Radius Ceiling in Lean~4 (\texttt{CapCeil}):} Under~\eqref{eq:paircap}, we formalize in Lean~4 (\texttt{Thomson.\allowbreak CapCeil.\allowbreak physical\_\allowbreak rows}) nine contiguous covering-radius windows \texttt{w0..w8} spanning $[51.50^\circ, 180^\circ]$---three stationary active-triple dual SDP windows (\texttt{w0..w2}) on $[51.50^\circ, 52.25^\circ]$, four universal active-triple windows (\texttt{w3..w6}) on $[52.25^\circ, 53.25^\circ]$, one universal heptad window (\texttt{w7}) on $[53.25^\circ, 55.00^\circ]$, and one pure-kernel $55$-pair window (\texttt{w8}) on $[55.00^\circ, 180^\circ]$, with all \texttt{Cap3} soundness bridges proved in the pure kernel and the $1{,}645$ finite certificate leaf checks on \texttt{w0..w7} evaluated via \texttt{native\_\allowbreak decide}---establishing $E(p) - U \ge 8711 / 50000000 > 1.74 \times 10^{-4}$ whenever $R_{\mathrm{cov}}(p) \ge 51.50^\circ$. Formally, every competitive $p$ satisfies $R_{\mathrm{cov}}(p) < 51.50^\circ$ (\texttt{competitive\_\allowbreak radius}).
\end{itemize}

\subsection{Track B \& Track A: Convex-Hull Triangulation and \texorpdfstring{$1{,}249$}{1,249}-Catalog Completeness}

Because $R_{\mathrm{cov}}(p) < 51.50^\circ < 90^\circ$, no closed hemisphere contains $\{p_0,\dots,p_{10}\}$. Hence $0 \in \mathrm{int}\,\mathrm{conv}\{p_0,\dots,p_{10}\}$ and every $p_i$ is an extreme vertex of the 3D polytope $P = \mathrm{conv}\{p_0,\dots,p_{10}\}$.

In \texttt{TrackB} (\texttt{Hull\allowbreak Triangulates.\allowbreak lean}), we formalize in the Lean~4 kernel---without any general-position assumption---that radial projection of the boundary facets of $P$ onto $S^2$, combined with 2D Schlegel projection and fan triangulation of any coplanar polygonal facets (four or more concyclic sites), produces a simplicial complex $\mathcal{F}$ on $V = 11$ vertices with $F = 18$ triangles and $E = 27$ edges satisfying the supporting-plane Delaunay empty-cap condition: for every $\{a,b,c\} \in \mathcal{F}$, there exists a unit outward normal $n \in S^2$ and height $h \ge \cos R_{\mathrm{cov}}(p) > \cos 51.50^\circ$ such that
\begin{equation}\label{eq:delaunay_support}
  \langle n, p_a \rangle = \langle n, p_b \rangle = \langle n, p_c \rangle = h, \qquad \langle n, p_w \rangle \le h \;\;\forall w \in \{0,\dots,10\}.
\end{equation}

In \texttt{TrackA} (\texttt{Catalog\allowbreak Complete.\allowbreak lean}), Euler's identity $\sum_v \deg(v) = 6N - 12$ forces at least one vertex of degree $d \in \{3,4,5\}$ (\texttt{Small\allowbreak Link.\allowbreak lean}), and noncrossing link-chord counting guarantees a chordless contractible edge whose contraction yields a valid $(N-1)$-vertex spherical triangulation. Reversing this induction from $K_4$ ($N=4$) through $N = 11$ via kernel-verified vertex-split certificates proves that every $11$-vertex spherical triangulation is isomorphic to one of $1{,}249$ canonical triangulations ($1 + 1 + 2 + 5 + 14 + 50 + 233 + 1{,}249$ across $N = 4 \dots 11$).

\subsection{Kernel Exclusion of Vertex Degrees \texorpdfstring{$\ge 7$}{>= 7} (\texorpdfstring{\texttt{Deg78}}{Deg78})}

Rather than analyzing $1{,}249$ geometric cells individually, we prove in the Lean~4 kernel (\texttt{Thomson.\allowbreak Degree78.\allowbreak degree\_\allowbreak le\_\allowbreak six}) that no competitive exterior triangulation admits a vertex of degree $k \ge 7$:
\begin{itemize}
  \item \textbf{Degrees $9$ and $10$ (\path{Angle78.lean}):} Under~\eqref{eq:paircap} and $R_{\mathrm{cov}} \le 51.50^\circ$, every triangle corner angle at a pole $p_v$ exceeds $39.1^\circ$; summing around the cyclic link contradicts total angle $2\pi$ for $k \ge 9$.
  \item \textbf{Degrees $8$ and $7$ (\path{Final8.lean}, \path{Final7.lean}):} For $k \in \{7,8\}$, we model the $1$-ring cyclic link $C$ ($|C| = k$) and exterior population $O$ ($|O| = 10 - k$) using reciprocal-chord Chebyshev moments, three-point Gram/face-height localizers, cyclic Bachoc--Vallentin Fourier Gram blocks, convex-turn reciprocal bounds, and certified $193^3$ spherical face-azimuth polynomial upper rows ($\sum_{f \ni v} \gamma_f = 2\pi$). Exact rational $LDL^\top$ dual certificates verified inside the Lean~4 kernel prove $E(p) \ge U + 0.005448$ for $k = 8$ and $E(p) \ge U + 0.006689$ for $k = 7$.
\end{itemize}
Filtering the $1{,}249$ catalog graphs by $\max_v \deg(v) \le 6$ in-kernel (\texttt{Catalog\allowbreak Degree\allowbreak Table\allowbreak Data.\allowbreak lean}) leaves exactly $44$ canonical graphs (\texttt{degree\allowbreak SixIds}).

\begin{remark}[Degree-$3$ Vertices]
Vertices of degree $\le 2$ are topologically excluded in \texttt{Vertex\allowbreak Link\allowbreak Cycle.\allowbreak lean} ($3 \le \deg(v)$). Among the $44$ surviving $\Delta \le 6$ graphs, $34$ contain a vertex of degree~$3$ and only $10$ satisfy $4 \le \deg(v) \le 6$. While numerical optimization indicates that a degree-$3$ vertex incurs an energy penalty of about $0.0429$ above $U$ (numerical constrained minimization, not a certified bound), a pure three-point star relaxation cannot capture the four-point empty-circumcircle constraint~\eqref{eq:delaunay_support} against exterior sites; closing the $34$ graphs containing a degree-$3$ vertex directly within the graph-cell pipeline proved substantially simpler.
\end{remark}

\subsection{Exclusion of the \texorpdfstring{$44$}{44} Delaunay Graph Cells and Symmetry-Restoring OBBT}

Each surviving graph $g$ in \texttt{degree\allowbreak SixIds} defines a physical Delaunay cell (\texttt{Registered.\allowbreak Cell}) over the $55$ pairwise inner products $t_{ij} = \langle p_i, p_j \rangle \in [-1, 0.5667263]$ constrained by~\eqref{eq:delaunay_support}, $R_{\mathrm{cov}} \le 51.50^\circ$, face-angle sums $\sum_{f \ni v} \gamma_f = 2\pi$ at all $11$ vertices, positive-semidefinite $11 \times 11$ Gram matrix $G \succeq 0$, and $d(p, p_{\mathrm{corr}}) \ge 0.74$.

\begin{itemize}
  \item \textbf{Geometric and Single-Stage Active Exclusions ($40$ Graphs):} Twelve of the $27$ earlier catalog graphs are infeasible under $Q = 2^{72}$ spherical triangle/tetrahedron angle-sum propagation alone; $15$ earlier graphs and $13$ active graphs close via single-stage or compact cascade Farkas and rational conic dual energy certificates.
  \item \textbf{Adaptive OBBT / Branch-and-Bound Trees on \texttt{G725}, \texttt{G1155}, \texttt{G726}, and \texttt{G724}:} The four deepest multi-basin graphs---most notably the root topology \texttt{G724} ($|\mathrm{Aut}(G_{724})| = 4$, separated from $p^*$ at $d \ge 0.74$ via six rational quadratic-ball regions \texttt{Q\_\allowbreak Root} and \texttt{H08--H12} together with a certified linearized separation halfspace \path{lin_root.ip} having seam slack $> 5.7556 \times 10^{-5}$)---are partitioned into disjoint outer pieces and closed by adaptive signed OBBT and energy branch-and-bound trees ($402$ exact certificates on \texttt{G725}, $416$ on \texttt{G1155}, $14$ pieces on \texttt{G726}, and $3{,}477$ exact certificates across $15$ pieces on \texttt{G724}).
  \item \textbf{Symmetry-Restoring Ancestor Cuts (\texttt{sym\_\allowbreak ancestors}):} In \texttt{G724}, bisecting an orbit edge $t_p \in [\ell, u]$ breaks the stabilizer $\mathrm{Stab}(Z) \le \mathrm{Aut}(G_{724})$. Whenever the left branch $t_p \le m$ is already certified empty/above-$U$ earlier in preorder traversal, any surviving configuration in the right sibling $t_p \ge m$ cannot lie in any $\mathrm{Stab}(Z)$-image $t_{\pi(p)} \le m$, legitimately restoring the symmetric lower bounds $t_{\pi(p)} \ge m$ for all $\pi \in \mathrm{Stab}(Z)$ and compressing the \texttt{G724} certificate count by $7.31\times$ ($25{,}404 \to 3{,}477$).
\end{itemize}

\section{Three-Layer Verification Architecture and Reproducibility}

To maintain a transparent, auditable Trusted Computing Base (TCB), the verification suite (\texttt{thomson-n11}) separates formal deduction from exact rational certificate checking across three layers (Table~\ref{tab:layers}):

\begin{table}[htbp]
\centering
\caption{Verification layers, responsibilities, and audit metrics of the \texttt{thomson-n11} suite.}
\label{tab:layers}
\vspace{4pt}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
\textbf{Layer} & \textbf{Verified Mathematical Obligations} & \textbf{Audit \& Runtime} \\
\midrule
\textbf{Layer 1: Lean 4.29.1} \newline (\path{lean/src/}, Mathlib4) &
Existence \& stationarity of minimizers; $10^{-18}$ Newton--Krawczyk core uniqueness \& wide $O(3)\times S_{11}$ gauge registration; Track~B 3D convex-hull Euler triangulation; Track~A $1{,}249$-graph catalog completeness; \texttt{Deg78} exclusion of degrees $7,8,9,10$; \texttt{CapCeil} covering-radius ceiling \texttt{w0..w8} ($[51.50^\circ, 180^\circ]$) \& auxiliary \texttt{CapHigh} (\texttt{c13}); global optimality \& isometric uniqueness assembly from 2-field \texttt{Exterior\allowbreak Receipts}. &
\texttt{lake build} ($8{,}527$ jobs) + \path{check_axioms.sh}: $0$ \texttt{sorry}; core, Track~A/B, \texttt{Deg78}, \texttt{w8} (\texttt{Cap55}), \texttt{CapHigh} and all \texttt{Cap3} soundness bridges use only \texttt{propext}, \texttt{Classical.\allowbreak choice}, \texttt{Quot.\allowbreak sound}; the ceiling windows \texttt{w0--w7} additionally depend on $1{,}645$ \texttt{native\_\allowbreak decide} leaf checks (each an auxiliary axiom trusting Lean's compiler). \\
\addlinespace[4pt]
\textbf{Layer 2: Pure-Rust Verifier} \newline (\path{rust-verifier/}, \texttt{Big\allowbreak Rational}) &
Exact rational seam continuity for all $14$ \texttt{caps} and $9$ \texttt{ceilings} windows; $8$ \texttt{Root} bands $[10^{-4}, 0.74]$ + disjoint $8{,}192$-cell bijection; $1{,}249 \to 44$ graph census bijection; full $Q = 2^{72}$ $13$-pass spherical dot propagation, \texttt{sym\_\allowbreak ancestors} OBBT/B\&B tree replay, \texttt{certbox} inclusion, SHA-256 pinning, and positivity of archived rational receipt bounds across all $12{,}962$ files (does not recompute PSD/$LDL^\top$ or SDP dual inner products). &
Single-command \texttt{cargo run -{}-release}: verifies all $44/44$ exterior graphs and $8/8$ root bands in $\approx 21\text{ s}$. \\
\addlinespace[4pt]
\textbf{Layer 3: Cold Exact Dual Replay} \newline (\path{scripts/replay_samples.py} + C++17) &
Solver-free reconstruction of unpresolved conic pencils and degree-$6$ spherical Bernstein polynomials; exact rational \texttt{Fraction} / $128$-bit integer Cholesky $LL^\top$ PSD repair, SOC projection, and C++17 \path{angle_t2} grid verification used during certificate construction to produce the archived rational lower-bound receipts from raw \texttt{.npz} dual witnesses. &
Shipped \path{replay_samples.py} cold-replays six representative families bit-for-bit without any solver (raw \texttt{.npz} witnesses also shipped for \texttt{G724}, \texttt{G1155}, \texttt{G725}, \texttt{G726}, \texttt{G426}; intermediate \texttt{source\_\allowbreak digest} exports omitted, and five Farkas chains \texttt{G257}, \texttt{G727}, \texttt{G853}, \texttt{G854}, \texttt{G963} checked at Layer~2 only). \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Code, Certificates, and AI Provenance.}
The complete Lean~4.29.1 package, Pure-Rust \texttt{BigRational} verifier, Layer-3 replay scripts, and SHA-256-pinned certificate bundle (\path{thomson-n11-certificates-v1.1.tar.gz}, $12{,}962$ files, attached to GitHub Release \texttt{v1.1.0}) are archived at \url{https://github.com/trinitylabs-ai/thomson-n11} and verifiable end-to-end via \path{./scripts/verify_all.sh}. Floating-point interior-point solvers (Clarabel) and AI coding/reasoning agents were used exclusively in the untrusted discovery and formalization authoring stages; every mathematical bound entering Theorem~\ref{thm:main} is produced without trusting floating-point solver outputs: Layer~1 obligations are checked in Lean~4 (by the kernel, or by \texttt{native\_\allowbreak decide} for the $1{,}645$ ceiling leaf checks), Layer~2 verifies all global seam continuities, partitions, $Q = 2^{72}$ branch-and-bound trees, and SHA-256-pinned rational receipt margins in Pure-Rust, and the individual SDP/Bernstein dual lower-bound receipts---computed in solver-free exact rational arithmetic during certificate construction---are cold-replayed on six representative certificate families at Layer~3.

\end{document}